\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,tikz}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{143956}
\definecolor{accent}{HTML}{006961}
\usepackage[hidelinks,pdfauthor={},pdfcreator={},pdfproducer={},pdftitle={Deciding disguised complex balance without a common number field}]{hyperref}
\title{Deciding disguised complex balance\\without a common number field}
\author{}
\date{2 January 2027}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\rk}{\operatorname{rank}}\newcommand{\im}{\operatorname{im}}
\newcommand{\col}{\operatorname{col}}
\newcommand{\norm}{\operatorname{N}}
\newcommand{\mic}{\mu\mathrm{M}}
\newcommand{\head}[1]{\par\smallskip\noindent{\bfseries#1.}\enspace}
\begin{document}
\maketitle
\begin{abstract}
Building on the flux formulation of Boros and coauthors, we ask when one can efficiently decide whether a mass-action vector field with fixed rational rates has a complex-balanced realization. Even for a chain of $m$ three-source blocks with rational input rates in $[1/2,1]$, the least degree of a number field containing all realizing rates can be $2^m$. We give a deterministic recognition algorithm that avoids constructing this field. Relative norms in pairs of number fields recover the full lattice of multiplicative relations among separately specified positive algebraic numbers in polynomial bit time. A linear relaxation partitions the sources into blocks. In each block, every balanced solution gives a nonsingular root of a square system with one variable per independent affine dependency. Recognition is fixed-parameter tractable in the maximum normalized block volume, even for unbounded block size and rank. We also characterize realizability over the rationals and determine how many coordinated rate adjustments suffice to restore compatibility under rational logarithmic gains. Lean verifies the norm criterion, the feasibility reductions and the sharp degree example. The bit bounds are proved in the text.
\end{abstract}

\section{The recognition problem}
A reaction network specifies how species interact. Its differential equations need not determine the network. We ask whether some network giving the same equations balances the incoming and outgoing fluxes at each complex.

A \emph{complex} is a vector $y\in\mathbb N^n$ of species counts, with zero allowed. At concentrations $x>0$, the reaction $y\to y'$ with rate constant $k$ has flux $kx^y$, where $x^y=\prod_h x_h^{y_h}$. It contributes $kx^y(y'-y)$ to the vector field. The system is \emph{complex balanced} at $x$ if the total incoming and outgoing fluxes agree at every complex. Detailed balance requires equality on each reverse pair.

A vector field $f$ exhibits \emph{disguised complex balance} \cite{flux,mdr} if it agrees on the entire positive orthant with the vector field of a finite reaction system that is complex balanced at one positive state. We allow all reactions on the same species, including reactions through auxiliary complexes. Realizing rates may be nonnegative real numbers, with zero denoting absence.

The input specifies positive rational rates or the aggregated drift $w_i$ at each distinct source $y_i$, so $f(x)=\sum_i x^{y_i}w_i$. A rational drift is kinetically valid if $w_{ih}\ge0$ whenever $y_{ih}=0$. The binary length $L$ counts coefficients, species indices and complex coordinates. Unused species can be suppressed. We count bit operations.

\begin{center}\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.44\linewidth}>{\raggedright\arraybackslash}p{.29\linewidth}@{}}
\toprule
\textbf{Question}&\textbf{Result}&\textbf{Proof status}\\\midrule
Arithmetic & Relation lattice from pairs of fields (Theorem~\ref{rel}) & Lean for the criterion and bases. Bit costs in text.\\
Recognition & One equation per affine dependency (Lemmas~\ref{elim}--\ref{span}, Theorem~\ref{decision}, Lemma~\ref{regular}) & Lean for feasibility and regularity. Time bounds in text.\\
Rate field & Volume bound and a sharp family (Theorems~\ref{deg} and~\ref{sharp}) & Lean for the Jacobian and sharp family. Volume in text.\\
Rational rates & Test on restricted supports (Appendix~\ref{rational}) & Lean for the equivalence.\\
Calibration & Rank and cycle criteria (Theorem~\ref{adjust}, Proposition~\ref{cycle}) & Lean for rank and the optimal factor. Timing in text.\\
\bottomrule
\end{tabular}
\end{center}

\head{How local balance leads to arithmetic}
Suppose three parts of a network independently require concentration ratios $x_2/x_1=a$, $x_3/x_2=b$ and $x_1/x_3=c$. They admit a common state exactly when $abc=1$. Even with rational input rates, each ratio may be an algebraic number in a different number field.

Section~\ref{arith} solves the resulting product problem. Sections~\ref{blocks} and~\ref{local} explain how to find the parts of the network, called blocks, and the ratios they force. The flux-dissipation identity \eqref{energy} in Section~\ref{blocks} determines the span of the active reaction vectors and rules out singular roots at balanced solutions.

\section{Multiplicative relations from pairs of fields}\label{arith}
In general, a cycle product becomes a product with signed integer exponents. We compute all such equalities at once. Here each positive real algebraic number is specified separately by a nonzero dense rational polynomial and a rational interval isolating a single real root, possibly repeated. This is the representation the network algorithm constructs in Section~\ref{local}.

\begin{thm}\label{rel}
Given separately encoded positive real algebraic numbers $a_1,\ldots,a_m$, one can deterministically compute in polynomial bit time a $\Z$-basis of
$\mathcal R(a)=\{e\in\Z^m:\prod_j a_j^{e_j}=1\}$.
One can also select entries $b_k$ with rationally independent logarithms and compute a full-column-rank rational matrix $C$ with $\log a=C\log b$ (column vectors).
\end{thm}
The single-field algorithms of Ge and their later treatments
\cite{ge,thesis,ls,vg} take time polynomial in the size of the supplied number field and its input elements. A common field can be too large. Our reduction uses the interpretation of norms as projections, related to the viewpoint of Fili and Miner \cite{fm}. Only finite sums are needed here.

\begin{proof}
Take $K_i=\Q(a_i)$ in the selected embeddings. For each ordered pair compute
\[
 d_{ij}=[K_iK_j:K_i],\quad n_{ij}=\norm_{K_iK_j/K_i}(a_j),\quad
 L_i=\mathop{\rm lcm}_j d_{ij},\quad D_i=\operatorname{diag}_j(L_i/d_{ij}).
\]
Appendix~\ref{pair} gives the polynomial construction, including repeated fields and nonnormal extensions. We claim
\begin{equation}\label{criterion}
 e\in\mathcal R(a)\quad\Longleftrightarrow\quad
 D_i e\in\mathcal R(n_{i1}^2,\ldots,n_{im}^2)\quad\text{for all }i .
\end{equation}
In the proof alone use $K=K_1\cdots K_m$. Write $r_i=[K:K_i]$ and $P=\prod_j a_j^{e_j}$. Each $d_{ij}$ divides $r_i$, so $L_i$ does too. By transitivity,
\[
 \norm_{K/K_i}(P)=\left(\prod_j n_{ij}^{e_j L_i/d_{ij}}\right)^{r_i/L_i}.
\]
If $P=1$, the real expression in parentheses is a sign. Conversely, the right side of \eqref{criterion} makes each norm have modulus one under every embedding. On the complex embeddings of $K$, counting conjugate embeddings separately, put $v(\tau)=\log|\tau(P)|$. For each embedding $\sigma$ of $K_i$, separability gives
\[
 \sum_{\tau|_{K_i}=\sigma}v(\tau)=\log|\sigma(\norm_{K/K_i}P)|=0.
\]
View $v$ as a vector in $\R^{\operatorname{Hom}(K,\mathbb C)}$. For each $i$, the vector $v_i(\tau)=e_i\log|\tau(a_i)|$ depends only on the restriction of $\tau$ to $K_i$. On each restriction fibre it is constant, while $v$ sums to zero. Thus $\langle v,v_i\rangle=0$. Since $v=\sum_i v_i$, we have
\[
 \sum_\tau v(\tau)^2=\langle v,v\rangle=\sum_i\langle v,v_i\rangle=0.
\] The selected real embedding and positivity give $P=1$.

Use Lenstra--Silverberg \cite[Prop.~8.2, preprint v2]{ls} or van Gent \cite[Thm.~4.75]{vg} to compute the integral relation basis in each supplied field for its squared list. These lattices are saturated since a positive number whose positive integral power is one equals one. Let $H_i$ have kernel the rational span of the $i$th lattice. Stack $H_iD_i$ into $H$ and clear row denominators. Then $\mathcal R(a)=\ker_{\Q}H\cap\Z^m$. Compute an integer kernel basis by unimodular normal form methods \cite{kb}. Clearing arbitrary rational basis vectors individually could miss integral relations.

Choose independent columns spanning $H$. Their indices select $b$, and the coordinates of column $j$ in that basis form row $j$ of $C$. Clearing denominators in each column identity proves the logarithmic identity by \eqref{criterion}. Conversely any rational dependence among selected logs would give a column dependence. The rows of $C$ indexed by the selected entries form the identity matrix. If the list is empty or all $a_j=1$, then $b$ is empty and $C$ has zero columns.

Since $d_{ij}\le[\Q(a_j):\Q]$, the bit length of $L_i$ is bounded by one plus the sum of the binary logarithms of input degrees. All matrices have polynomial dimensions and bit sizes by the field algorithms and rational elimination. No large power is expanded. For any rational exponent matrix $E$, the compact products have logarithms $(EC)\log b$ with the positive root convention.
\end{proof}
\head{Scope}
The norm equivalence and the existence of both bases are formalized in Lean. The construction of the pair fields, the algorithms for relations within one field and the bit bounds use the arguments and references above.

\head{Why the squares matter}
For $(2,\sqrt2,\sqrt3,2\sqrt6)$ and $e=(1,1,1,-1)$ the product is one. Yet in the row for $a_1=2$, where $K_1=\Q$, the unsquared product is $2^2(-2)(-3)(-24)^{-1}=-1$.

\head{What absolute norms miss}
The roots $a<b<c$ of $T^3-7T^2+11T-1$ lie in $(0,1),(2,3),(4,5)$. Each has absolute norm one, so absolute norms cannot distinguish $abc=1$ from $a^2c=a/b\ne1$. The polynomial is irreducible by the rational root test and has nonsquare discriminant $592$. Thus over $\Q(a)$ the relative degrees are $1,2,2$, so $D_1=\operatorname{diag}(2,1,1)$, and the norms of $b,c$ are both $bc=1/a$. For $a^2c$ the unsquared row product is $a^4/a=a^3\ne\pm1$. The product of the absolute degrees, $27$, would fail to clear the relative denominator two.

\section{From fixed drifts to connected blocks}\label{blocks}
At each source $y_i$ sum the outgoing rate-weighted displacements to obtain $w_i$. Call sources with $w_i\ne0$ \emph{active}. All other complexes in a realization are \emph{auxiliary complexes}. The zero vector field has the empty realization. For a nonzero vector field we can restrict the search to active sources.

\begin{lem}\label{elim}
At $x>0$ feasibility is equivalent to fluxes $q_{ij}\ge0$ on the active sources, with $q_{ii}=0$, satisfying
\begin{equation}\label{flux}
 \sum_j q_{ij}=\sum_j q_{ji},\qquad
 \sum_j q_{ij}(y_j-y_i)=t_iw_i,\qquad t_i=x^{y_i}.
\end{equation}
Eliminating auxiliary complexes preserves any real subfield containing the rates.
\end{lem}
\begin{proof}
Distinct monomials are independent on the open orthant. Thus every auxiliary complex $v$ has zero drift. Drop loops. If its outflux $a$ vanishes so does its influx. Otherwise redistribute $q_{iv}$ in proportions $q_{vj}/a$ to destinations $j$. The weighted mean destination is $v$, preserving the incoming tails' drifts. Balance preserves each destination's influx. Discard new loops and iterate. The added rate is $k_{iv}k_{vj}/\sum_h k_{vh}$ because the monomial factors cancel. Conversely divide each row by $t_i$ to recover rates.
\end{proof}

For fixed input rates, real quantifier elimination in \eqref{flux} always decides feasibility. Repeated squaring expresses each binary-encoded power by a sequence of quadratic equations of length linear in the exponent's bit length. General elimination can take exponential time in the resulting variable count. If original rates are instead freely chosen, keep every original source, replace $t_iw_i$ by $\sum_{e:i\to z}u_e(z-y_i)$ and require $u_e\ge1$. This rational linear program (LP) is exact by common flux scaling in one direction and the unit state in the other.

\head{Support at specified drifts}
Flux methods and maximal realization graphs are developed in \cite{flux}. Positive algebraic descriptions of the parameter locus appear in \cite[Thms.~16 and 20]{mdr}. Here each $w_i$ is fixed. Relax only the monomials in \eqref{flux} to independent positive activities, scaled by homogeneity to $t_i\ge1$. Reject infeasibility. For each ordered edge test the additional condition $q_{ij}\ge1$. Homogeneity makes this a test for possible positivity. Summing rational LP witnesses gives one witness positive on the entire union. The connected components of the resulting undirected graph are our \emph{blocks} $B$. A \emph{genuine} solution has $t_i=x^{y_i}$ at a common $x>0$. Every such solution uses only edges within blocks. We make no inference that an individual relaxed edge occurs in a genuine realization.

A set $S$ of species is a \emph{drift siphon} if every source $y_i$ that avoids $S$ satisfies $w_{ih}=0$ for all $h\in S$. Zero drift and nonnegative displacements on $S$ exclude flow from avoiding to meeting sources, and summed balance excludes the reverse. For the corresponding graph argument see Boros \cite[Props.~6.5.3 and 6.5.10]{boros}. Two sources belong to the same siphon class if they meet exactly the same drift siphons. Each block lies within a single class. The partition uses only polynomially many rational LPs \cite{lp}.

\begin{lem}\label{span}
Choose an anchor source $y_1$ in $B$. Let $W_B$ have columns $w_i$ in a block. Every balanced solution with positive activities there has active differences spanning
$K_B=\im W_B=\operatorname{span}\{y_i-y_1:i\in B\}$.
If a genuine solution exists, every positive equilibrium of the block vector field has the same ratios $x^{y_i-y_1}$ as that solution and is balanced for the same realizing rates.
\end{lem}
\begin{proof}
Expand the square and use equal incoming and outgoing totals to obtain the flux-dissipation identity
\begin{equation}\label{energy}
 \sum_{ij}q_{ij}[h^\top(y_j-y_i)]^2
 =-2\sum_i t_i(h^\top y_i)(h^\top w_i).
\end{equation}
Hence $h\perp\im W_B$ annihilates every active difference. The reverse span inclusion follows from the drift rows. Apply this first to the connected union witness, whose differences span all anchor differences by paths, then to any solution, even a disconnected one.

At a genuine witness $x^*$ put $x=x^*\circ\exp z$ and $a_i=\exp(y_i^\top z)$. For the block vector field $f_B(x)=\sum_{i\in B}x^{y_i}w_i$,
\[
 z^\top f_B(x)=\sum_{ij}q_{ij}a_i\log(a_j/a_i)
 \le\sum_{ij}q_{ij}(a_j-a_i)=0 .
\]
At a zero of $f_B$ equality forces $a_i=a_j$ along every active edge. The span identity gives this for all pairs. Conversely a common multiplier preserves flux balance. Any balanced witness makes the block vector field vanish by summing \eqref{flux}.
\end{proof}

Consequently $r_B=\rk W_B$ independent anchor differences suffice and are minimal by codimension in log space. The LP can split a single siphon class into several blocks. On $(1,1),(3,1),(1,2),(3,2)$ take only horizontal reversible pairs at rates $2,1$ from left to right and back. All sources have the same support. Extremality and zero vertical drift forbid vertical transfers. The horizontal ratio is two, while the vertical ratio is arbitrary. The LP separates the two levels.

\section{A square system indexed by affine dependencies}\label{local}
Fix a block $B$ and write $s=|B|$, $r=\rk W_B$, $d=s-1-r$. The augmented matrix $A$ has columns $(1,y_i^\top)^\top$ and rank $r+1$ by Lemma~\ref{span}. Its kernel consists of the affine dependencies among the sources,
\[
 \ker A=\{u:\ \textstyle\sum_i u_i=0,\quad\sum_i u_i y_i=0\}.
\]
It has dimension $d$. Choose any $r+1$ independent columns. Express each remaining column in that basis and clear denominators, dividing out the gcd. These fundamental relations $u^1,\dots,u^d$ span $\ker A$ over $\Q$. Define
\[
 D=\max\left(\{1\}\cup\left\{\sum_i (u_i^\ell)^+:1\le\ell\le d\right\}\right),
 \qquad a^\pm=\max(\pm a,0).
\]
The choice can affect $D$. No minimization is required.

\begin{thm}\label{decision}
For blocks obtained by the support LP, deterministic recognition takes
\begin{equation}\label{time}
 L^{O(1)}\max_B (2+d_B D_B)^{O(d_B+1)}
\end{equation}
bit operations with absolute implied constants. An infeasible relaxation or empty input is decided in polynomial time. In particular, polynomial numerical degrees suffice at bounded $d_B$.
\end{thm}

Why are there exactly $d$ unknowns? Summing the drift equations in \eqref{flux} and using balance gives $W_Bt=0$. Lemma~\ref{span} gives $\dim\ker W_B=s-r$. Divide activities and fluxes by the positive anchor activity. The slice $t_1=1$ has dimension $(s-r)-1=d$, exactly the number of independent affine dependencies. Parametrize this slice by $t=t^0+Nz$, with rational data and $N$ injective on $\R^d$. For $t>0$ the monomial ratios must satisfy the square system
\begin{equation}\label{bin}
 F_\ell(z)=\prod_i t_i(z)^{(u_i^\ell)^+}
             -\prod_i t_i(z)^{(u_i^\ell)^-}=0,\qquad 1\le\ell\le d.
\end{equation}
These equations also suffice. Taking logarithms gives $(u^\ell)^\top\log t=0$ for each $\ell$, hence $\log t\in\im A^\top$. Subtracting the anchor equation gives $t_i=x^{y_i-y_1}$ for some $x>0$. Positivity turns the binomials into real linear equalities, so clearing denominators in a rational basis suffices here. The integral lattice basis in Theorem~\ref{rel} answers the stronger question of generating every integer relation.

\begin{lem}\label{regular}
Every positive solution of \eqref{bin} admitting balanced fluxes is a regular isolated root.
\end{lem}
\begin{proof}
Suppose $\dot t=N\dot z$ kills the linearization. Dividing each differential by the common positive monomial gives $(u^\ell)^\top(\dot t/t)=0$, with coordinatewise division. Thus $\dot t_i=t_i(\beta+h^\top y_i)$. Since $W_Bt=W_B\dot t=0$, \eqref{energy} gives
\[
 0=h^\top W_B\dot t=\sum_i t_i(h^\top y_i)(h^\top w_i)
 =-\tfrac12\sum_{ij}q_{ij}\big(h^\top(y_j-y_i)\big)^2 .
\]
Lemma~\ref{span} makes all $h^\top y_i$ equal. Now $\dot t_1=0$ forces $\dot t=0$, hence $\dot z=0$. The square Jacobian is invertible, also over $\mathbb C$.
\end{proof}

\head{Why retain the flux test}
A regular root with positive activities gives zero net drift $W_Bt=0$. It may still be impossible to balance nonnegative fluxes at every source. For ordered scalar sources $y_1<\cdots<y_s$, let $P_k=\sum_{i\le k}t_iw_i$. Balance requires $P_s=0$ and $P_k\ge0$. Indeed, by balance $P_k$ equals the flux-weighted sum of destinations of edges leaving the prefix minus that for edges entering it. The amounts are equal and outgoing destinations are higher. Conversely send $P_k/(y_{k+1}-y_k)$ symmetrically between neighbours. At $0,1,2,3$ with drifts $(1,-2,2,-1)$, relaxed activities $(1,1/4,1/4,1)$ pass strictly on proper prefixes. Yet the vector field $(1-x)(x^2-x+1)$ has just the regular positive zero $1$, where $P_2=-1$. In \eqref{bin} the first two activities determine the others as powers by the affine relations, and the simple scalar zero gives a trivial tangent kernel. Thus $t=(1,1,1,1)$ gives a regular positive root of \eqref{bin} that fails the flux LP.

\begin{proof}[Proof of Theorem~\ref{decision}]
For $d=0$ test the unique rational tuple for positivity and solve \eqref{flux} by rational LP. Otherwise enumerate only the regular real roots of \eqref{bin}. Test activity signs and the linear flux problem separately at each. Lemma~\ref{regular} proves completeness. Appendix~\ref{cost} proves the bound for this order of operations. Reject if a block fails. For a successful root retain $r_B$ independent rows $y_j-y_1$ and the associated algebraic numbers $t_j$. We keep each row intact. For example, reducing $x_2^2/x_1^2=16$ gives $x_2/x_1=4$, but the same operation with right side $2$ introduces $\sqrt2$.

Stack these rows across blocks in $M$ and the corresponding values in $\gamma$. Each row prescribes one monomial ratio. Taking logarithms gives one linear equation per row. Lemma~\ref{span} says a common state exists precisely when $Mz=\log\gamma$ is consistent, with $x=\exp z$. Necessity follows by restriction. Conversely the same local rates balance at this state, so their union realizes the entire vector field. For a rational row basis $H$ of the left kernel of $M$, apply Theorem~\ref{rel} to write $\log\gamma=C\log b$. By rational independence, consistency is equivalent to
\begin{equation}\label{HC}
 HC=0.
\end{equation}
Equivalently test each cleared row separately by \eqref{criterion}. Multiplying different tests could cancel errors. Pivot minors have polynomial bit length, even if their values are exponential, and there are at most linearly many rows in the source count. The arithmetic cost is polynomial in the total exported size, preserving \eqref{time}. A rational section of $M$ on its image expresses a solution as rational linear combinations of the prescribed logs, so a common state has a compact rational-power description.
\end{proof}
\head{Scope}
The formal proof combines arbitrary-complex elimination with the binomial equations and proves the matrix criterion for a supplied partition, local states and log coordinates. It retains all within-block anchor rows, including zero rows. Removing dependent rows gives the smaller system used in the algorithm. The enumeration and its cost are treated in Appendix~\ref{cost}.

\begin{cor}
For at most $s_0$ active sources per siphon class and coordinates bounded by $B_0$, the cost is $F(s_0,B_0)L^{O(1)}$, without restrictions on intersections among the local number fields.
\end{cor}
\begin{proof}
Blocks refine the classes. A pivot minor of $A$ using independent rows has magnitude at most $(r+1)!\max(1,B_0)^{r+1}$. Cramer's rule bounds $D$ by $s_0$ times this quantity. No step requires the intersection pattern of the local number fields.
\end{proof}

\section{Intrinsic volume and the field of rates}\label{volume}
Let $\Lambda_B=\sum_i\Z(y_i-y_1)$ and define the \emph{normalized block volume} $V_B$ as the volume of the convex hull of the differences, measured in a basis of this lattice and multiplied by $r!$. Changing the lattice basis preserves $V_B$. Replacing $\Lambda_B$ by its saturation in the species lattice can increase $V_B$. Mixed volumes have been used to study steady-state counts \cite{gross,small}. Here they control the field of a realizing system.

\begin{thm}\label{deg}
With $V=\max_B V_B$, recognition costs $L^{O(1)}(2+V)^{O(V)}$. Whenever feasible, there is a realization on the active sources whose rates lie in a real number field of degree at most
\[
 \prod_B \min\{V_B,D_B^{d_B}\}.
\]
\end{thm}
\begin{proof}
Triangulate using every point, inserting unused points by subdivision. The dual graph is connected (join interior points by generic paths). Each simplex has positive integral volume. Starting with one simplex, each new simplex in a spanning-tree traversal introduces at most one new vertex. Hence $V_B\ge s-r=d+1$.

For a fundamental relation consider the pivot simplex and its extra point. The alternating maximal minors in lattice coordinates give a dependence. Orient its extra coefficient positively, equal to the pivot volume. Other positive coefficients correspond to negative barycentric coordinates of the extra point. They are volumes of pyramids on the visible facets, by replacing the respective pivot vertex. Together with the simplex these fill the enlarged hull with disjoint interiors, as seen by rays from the extra point. Coplanar facets contribute zero. Dividing by the gcd can only reduce the sum, so $D_B\le V_B$. Substitute into \eqref{time}. Computing volume is unnecessary.

At a successful root the joint field $\Q(t)$ has degree at most $D^d$ by regularity and the isolated-root bound in Appendix~\ref{cost}. For the other bound take a lattice basis matrix $P$, write $y_i-y_1=Pa_i$ with integral $a_i$, and $w_i=Pc_i$ with rational $c_i$ by Lemma~\ref{span}. Put $v=\exp(P^\top\log x)$. Then $t_i=v^{a_i}$ and
\[
 \sum_i c_iv^{a_i}=0,\qquad J=\sum_i t_i c_i a_i^\top
\]
is the system and its logarithmic Jacobian. The $a_i$ generate $\Z^r$ over $\Z$, so $v$ and $t$ generate the same field by Laurent products. For $u\ne0$ choose $P^\top h=u$. By stationarity the anchor term cancels, and \eqref{energy} gives
\[
 u^\top Ju=-\tfrac12\sum_{ij}q_{ij}\big(u^\top(a_j-a_i)\big)^2<0
\]
by the active span. This proves nonsingularity without symmetry. Every conjugate is an isolated torus root. The isolated-root Bernstein--Kushnirenko bound \cite{ps} bounds their number by the mixed volume of the Newton polytopes, at most $V_B$ by inclusion in the common hull. No genericity of coefficients is required.

Finally minimize the support of a feasible nonnegative flux vector in each block. Its used columns in the linear equations are independent, since a dependence could be followed in one direction until a coordinate vanished. Solving on independent rows gives fluxes and rates $q_{ij}/t_i$ in $\Q(t)$. The compositum degree is bounded by the product, and a common state does not change the rates.
\end{proof}
\head{Scope}
Lean verifies the strict sign of the logarithmic Jacobian and the passage from feasible fluxes to rates over a specified field. The volume comparison, isolated-root bounds and the resulting bounds in terms of volume are proved here by conventional arguments.

\head{Unbounded rank at volume two}
Take $0,e_1,2e_1,e_2,\ldots,e_r$, apply a common positive integer stretch and translate into the positive orthant. The complete symmetric unit-rate graph balances at one. In the generated lattice the two simplices cut at $e_1$ are unimodular. Thus $d=1$, $D=V_B=2$ even as the rank $r$, source count $r+2$ and coordinate bit lengths grow.

Can the realizing rates be rational? Appendix~\ref{rational} answers this within the same bound \eqref{time} by grouping sources whose equilibrium activities have rational ratios.

\section{When every realization needs a large field}\label{path}
\begin{lem}\label{ray}
In any realization with rates in a real field $F$, after eliminating auxiliary complexes (Lemma~\ref{elim}), monomial ratios within each connected component of the positive support belong to $F$.
\end{lem}
\begin{proof}
Lemma~\ref{elim} preserves $F$. Balance makes every weak component strongly connected, since a source component in its acyclic condensation has no outgoing flux. The rate matrix with off-diagonal entries $k_{ij}$ and diagonal entries $-\sum_{j\ne i} k_{ij}$ has only constant right nullvectors on a component by the maximum principle. Its left kernel therefore has dimension one and has a basis over $F$ by elimination. The equilibrium monomials lie on this ray, proving the claim.
\end{proof}

Already on sources $0,1,k$ with drifts $2,2,-1$ for $k\ge2$, the unique positive equilibrium solves $x^k-2x-2=0$ by the sign change rule. Prefix sums $2,2+2x$ give balanced fluxes. No nonzero drift permits an isolated vertex, so the three sources form one component. Lemma~\ref{ray} puts $x$ in the rate field. Eisenstein at two gives degree $k=V_B$.

\begin{thm}\label{sharp}
For every $m\ge1$ there is a connected species--reaction incidence graph with $m$ three-source blocks of volume two and rational input rates in $[1/2,1]$. The vector field admits a detailed-balanced realization. The least degree of a common number field for the realizing rates is $2^m$, even allowing arbitrary auxiliary complexes. A single terminal concentration ratio has the same degree.
\end{thm}
\begin{proof}
Use species $I_0,\ldots,I_m$ and private tags $F_j$. In block $j$ take sites
\[
 F_j+2I_{j-1},\qquad F_j+I_{j-1}+I_j,\qquad F_j+2I_j .
\]
Index these by $0,1,2$. Use $0\to1$, $1\to2$, $2\to1$ at rates $a_j,b,1$, with $b=1/2$. The drifts along $I_j-I_{j-1}$ are $a_j,b,-1$. Tags are siphons and consecutive blocks share a species. The three sites are consecutive lattice points in their generated line.

Take distinct primes $p_j$, for example the first $m$, and set
\[
 H_j=8m\lceil\sqrt{p_j}\rceil,\quad
 u_j=\frac{\lceil3H_j/(2\sqrt{p_j})\rceil}{H_j},\quad
 a_j=\frac{p_j u_j^2-b^2}{4},\qquad r_j=\frac{b+u_j\sqrt{p_j}}2 .
\]
Integer square roots suffice for rounding, since the numerator of $u_j$ is
$1+\lfloor\sqrt{\lfloor9H_j^2/(4p_j)\rfloor}\rfloor$. Irrationality and the rounding error give
$3/2<u_j\sqrt{p_j}<3/2+1/(8m)$. Thus $1/2<a_j<3/5$ and $1<r_j<1+1/(16m)$. The data have polynomial total length.

Write $i_j$ for the concentration of $I_j$ and set $i_j/i_{j-1}=r_j$ along the path. Then $r_j^2=a_j+br_j$. At activities $(1,r_j,r_j^2)$ send symmetric adjacent fluxes $a_j,r_j^2$. The respective forward and reverse rates on the two pairs are
\[
 (a_j,r_j-b),\qquad (r_j,1).
\]
They recover the middle drift $b$ and give detailed balance. Connectivity proves these triples are exactly the relaxed blocks. The terminal ratio lies strictly between $1$ and $e^{1/16}<1.065$.

For any alternative, eliminate auxiliary complexes. Each tag separates its triple, which must be connected since all three drifts are nonzero. Block stationarity forces its unique positive ratio $r_j$. Lemma~\ref{ray} therefore forces $\sqrt{p_j}=(2r_j-b)/u_j$ into every rate field.

The prime square classes give a field of degree $2^m$. Indeed, inductively the squarefree products of the previous radicals form a basis with distinct characters under independent sign flips. A square root of a nonzero rational in this field is a simultaneous eigenvector, hence a rational multiple of one basis element. The next prime has a new square class by unique factorization. Adjoining its root doubles the degree and extends the sign actions. The displayed rates attain the bound. Every nonidentity sign flip strictly decreases the modulus of $\prod_j r_j$ since each changed factor has smaller modulus. Its orbit thus has size $2^m$.
\end{proof}
\head{Scope}
The formal statement takes any $m$ distinct primes as input. It proves existence of rational rates in the indicated interval, the symmetric flux construction, the lower bound against arbitrary realizations and the degree of the product of the ratios. The particular rounding rule and input length are treated in the text.

\begin{figure}[!htbp]
\centering\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[anchor=west,font=\sffamily\bfseries\small,text=ink] at (0,3.8) {Three adjacent blocks};
\foreach \j in {1,2,3}{
 \pgfmathtruncatemacro{\i}{\j-1}
 \pgfmathsetmacro{\xx}{.45+2.05*\i}
 \draw[thick,->,ink] (\xx+.27,2.28)--++(1.51,0) node[midway,above] {$r_{\j}$};
 \node at (\xx,2.28) {$I_{\i}$};
 \node[draw=accent,rounded corners=2pt,fill=accent!5,inner sep=3pt] at (\xx+1.025,1.56) {$F_{\j}$};
 \draw[accent,dotted,thick] (\xx+1.025,1.85)--++(0,.43);
}
\node at (6.6,2.28) {$I_3$};
\node at (3.5,.65) {$i_3/i_0=r_1r_2r_3$};
\node[font=\sffamily\bfseries\small,text=ink,anchor=west] at (7.55,3.8) {Field degree};
\begin{scope}[shift={(8.25,.52)},x=.73cm,y=.36cm]
\foreach \y/\n in {1/2,3/8,5/32,7/128}{
 \draw[black!18] (1,\y)--(8,\y);
 \node[left,font=\footnotesize] at (1,\y) {\n};}
\draw (1,8)--(1,0)--(8,0);
\foreach \i in {1,...,8}{\node[below,font=\footnotesize] at (\i,0){\i};}
\draw[very thick,ink] (1,1)--(8,8) node[right,font=\small] {$2^m$};
\draw[thick,dashed,accent] (1,1)--(8,1) node[right,font=\footnotesize] {local};
\foreach \i in {1,...,6}{\fill[ink] (\i,\i) circle (2pt);}
\node[font=\footnotesize] at (4.5,-1.4) {Blocks $m$};
\end{scope}
\end{tikzpicture}
\caption{Along the tagged path (left), each step fixes a quadratic ratio. On the right the lines give the proved degrees, with the vertical axis in powers of two. Filled circles mark the six terminal polynomial degrees computed independently in Appendix~\ref{replay}.}
\end{figure}

Theorem~\ref{decision} recognizes this family in polynomial time. Each block has $d_B=1$ and $D_B=2$ and contributes one quadratic ratio. On the path these ratios can be assigned successively. If we add a tagged reversible pair prescribing a rational terminal ratio $q$, compatibility requires $\prod_j r_j=q$. Theorem~\ref{rel} checks this equality using pair fields of degree at most four. The exponential degree in Theorem~\ref{sharp} concerns a common field for the rates. It gives no lower bound on recognition time or numerical conditioning.

 Omitting tags and using disjoint pairs of species gives the same rate-field bound at molecularity two, since each pair is a siphon. The connected version is a formal mass-action model. No elementary three-body mechanism is assumed.

\section{Measuring and correcting incompatibility}\label{cal}
Each block may admit a balanced realization while the blocks disagree on the concentrations they share. When \eqref{HC} fails, how many independent changes to the rates would reconcile them? We answer this for a specified class of rate adjustments.

Assume each block is feasible. Fix concentration units so logarithms use dimensionless numerical values. Let $\ell=\log\gamma=C\beta$ as in \eqref{HC}, where the entries of $\beta$ are rationally independent. The number $\delta=\sum_B r_B-\rk M$ counts independent linear constraints on the prescribed log ratios. It depends only on the rows of $M$. The entries of $H\ell$ measure the discrepancies in these constraints. Their rational span has dimension
\[
 \rho=\rk_{\Q}(HC)=\rk_{\Q}[M\ C]-\rk_{\Q}M\le\delta.
\]
We call $\rho$ the \emph{incompatibility rank}. Two distinct constraints can contribute only one to $\rho$ if their nonzero discrepancies are rational multiples of one another. The formula follows because $\ker H=\col M$ and rational combinations of the entries of $H\ell$ vanish precisely on the left kernel of $HC$. This also explains invariance under rational changes of row bases or log coordinates. Other choices of independent anchor rows are related by invertible rational transformations, with the same transformations on their prescribed logs by local consistency.

\begin{thm}\label{adjust}
Multiply all rates leaving $y_i$ in block $B$ by
$\exp(c_B+y_i^\top U_B\eta)$ with rational gains $U_B$, arbitrary block time shifts $c_B$ and shared real controls $\eta$. Put $G_B=M_BU_B$ and stack them into $G$. A fixed design permits correction exactly when
$\col(HC)\subseteq\col(HG)$. With free rational design the minimum number of controls is $\rho$.
\end{thm}
\begin{proof}
The factor $e^{c_B}$ rescales time within the block. The remaining multiplier shifts the log concentrations by $U_B\eta$, since the adjusted vector field at $x$ equals $e^{c_B} f_B(x\circ\exp(U_B\eta))$. The same source scaling on a source-only realization transports balance in both directions. Inverse scaling of independent activities preserves the relaxed support. Thus locally infeasible blocks stay infeasible, and the global requirement is
\[
 Mz+G\eta=\ell,\qquad z=\log x.
\]
Any rational row annihilating $HG$ must annihilate $HC$ by independence of $\beta$, proving necessity. Conversely solve $HGX=HC$ over $\Q$ and take $\eta=X\beta$. The rank lower bound is attained by choosing $\rho$ columns of $C$ whose images span $\col(HC)$. Each $M_B$ has full row rank, so the chosen design lifts to rational $U_B$. Clearing column denominators and inversely scaling controls permits integral gains.
\end{proof}

A single control may change rates at many sources. Thus $\rho$ counts adjustable parameters and need not count the reactions changed. Arbitrary target-dependent real gains could encode a correction in a single column. For a consistent design and rational positive definite symmetric weight $S$, choose independent rows $G_0$ of $HG$ and corresponding rows $H_0$ of $H$. The minimum of $\eta^\top S\eta$ is attained at
\[
 \eta_*=S^{-1}G_0^\top(G_0S^{-1}G_0^\top)^{-1}H_0\ell
\]
(or zero at rank zero), since this feasible vector is $S$-orthogonal to $\ker G_0$. The settings are compact rational powers after exponentiation. Comparing arbitrary budgets is a separate question. For broader kinetic parameter balancing see \cite{lubitz}.

\subsection{Independent tolerances on reversible pairs}
For each edge $e:u\to v$ of a multigraph on distinct species take a private tag and pair $E_e+X_u\rightleftarrows E_e+X_v$ with positive rational forward-to-reverse ratio $\gamma_e$. Tags and Lemma~\ref{elim} force the entire vector field to satisfy the ratio condition $x_v/x_u=\gamma_e$ even with alternative realizations. Give the two directed arcs weights $g_{uv}=\gamma_e$, $g_{vu}=1/\gamma_e$, retaining parallel arcs.

\begin{prop}\label{cycle}
If each rate may independently change by a factor in $[1/f,f]$, the least admissible $f$ is
\[
 f_*=\max\left(\{1\}\cup\left\{\left(\prod_{a\in C}g_a\right)^{1/(2|C|)}
 : C\text{ a directed simple cycle}\right\}\right).
\]
A maximizing cycle when $f_*>1$ and attaining adjustments are computable in polynomial bit time.
\end{prop}
\begin{proof}
Both rates may move, so the arc inequalities are $x_v\ge x_u g_{uv}/f^2$. Multiplication around cycles proves necessity. At the bound every closed walk has corrected weight at most one by decomposition. Take the largest product of corrected weights over paths ending at each vertex, including the empty path. Deleting cycles cannot decrease a product, so $n-1$ arcs suffice for $n$ species. Extending an optimal path proves each inequality. Multiply the forward rate by $h_e=\sqrt{(x_v/x_u)/\gamma_e}$ and divide the reverse by $h_e$. Both factors are admissible.

For each start propagate maximum rational products by exact length through $n$, retaining predecessors and inspecting returns. Compare $P^{1/k}$ with $Q^{1/l}$ via $P^l,Q^k$. This takes $O(n^2|E|)$ arc updates and polynomial bit lengths. Split a winning walk into cycles if necessary. For $f_*^{2k}=P$ (use $P=k=1$ at unity), path maximization with weights $g_a^k/P$ gives $x_v^k$ rationally. The remaining settings are radicals.
\end{proof}
\head{Scope}
The formal calibration results start with the log equations. They cover the rank minimum, its lift to species gains and the formula for the least tolerance over simple cycles. The algorithm for finding a maximizing cycle and the quadratic cost formula are given in the text.
This is the cycle-mean principle \cite{karp} in multiplicative form, related to log-Chebyshev comparison \cite{kriv}. A triangle with ratios $2,3,1/3$ gives $f_*^6=2$, unchanged by attaching a tree edge of ratio seven. For prescribed ratio intervals $[L_e,U_e]$ use weights $L_e,1/U_e$ and test cycle products against one.

\subsection{A stable trace with incompatible pathways}
A concentration trace can agree exactly with that of a single reversible reaction even when its constituent pathways carry nonzero currents at equilibrium. Take three conserved catalysts in $E_j+A\rightleftarrows E_j+B$. In $\mic^{-1}\mathrm{s}^{-1}$ set all reverse rates to $0.100$ and forward rates to $0.100,0.120,0.125$. These synthetic values require $B/A=1,6/5,5/4$ simultaneously, which is impossible. Yet fixing each catalyst at $0.100\,\mic$ and $A+B=100\,\mic$ gives
\[
 \dot B=0.0345 A-0.0300 B,\qquad
 B(t)=B_*+(B(0)-B_*)e^{-0.0645t}
\]
with $t$ in seconds. The time constant is $2000/129\approx15.50$ seconds. At $(A_*,B_*)=(2000,2300)/43\,\mic$ the net forward currents are $(-3,1,2)/43\,\mic\,\mathrm{s}^{-1}$. Thus $B_*/A_*=23/20$ hides three nonzero currents whose sum vanishes.

\begin{figure}[htbp]
\centering\begin{tikzpicture}[font=\footnotesize]
\foreach \k/\f/\lab in {0/1.05/{1.05},1/1.05737126344/{f_*}}{
\begin{scope}[shift={({5.2*\k+.65},0)},x=8cm,y=.72cm]
\node[text=ink,font=\small] at (.25,3.96) {$f=\lab$};
\draw (0,.5)--(.51,.5);
\foreach \a in {.9,1,1.1,1.2,1.3,1.4}{
 \draw (\a-.9,.5)--++(0,-.09) node[below]{\a};}
\foreach \j/\g in {1/1,2/1.2,3/1.25}{
 \node[left] at (0,4-\j) {$E_{\j}$};
 \draw[very thick,ink,|-|] ({\g/(\f*\f)-.9},4-\j)--({\g*\f*\f-.9},4-\j);
}
\ifnum\k=1
\draw[accent,dashed,thick] ({sqrt(5)/2-.9},.5)--++(0,2.92);
\fi
\node at (.25,-.52) {$B/A$};
\end{scope}}
\begin{scope}[shift={(13.15,0)},x=.56cm,y=.72cm]
\node[text=ink,font=\small] at (0,3.96) {Net currents};
\draw (0,.6)--(0,3.45);
\foreach \j/\c in {1/-3,2/1,3/2}{
 \fill[accent] (0,4-\j-.14) rectangle (\c,4-\j+.14);
 \node[left] at (-3.15,4-\j) {$E_{\j}$};
}
\draw (-3,.5)--(3,.5);
\foreach \c in {-3,0,2}{\draw (\c,.5)--++(0,-.09) node[below] {$\c$};}
\node at (0,-.52) {Units of $1/43\,\mic\,\mathrm{s}^{-1}$};
\node at (0,-1.12) {$-3+1+2=0$};
\end{scope}
\end{tikzpicture}
\caption{Left and centre, attainable dimensionless $B/A$ intervals for each path, $[\gamma_j/f^2,\gamma_j f^2]$. The dashed line marks first contact at $\sqrt5/2$. Right, currents at the original slice equilibrium with each catalyst fixed at $0.100\,\mic$. Positive means net $A\to B$.}
\end{figure}

In the coordinate $\log(B/A)$ the matrix $M$ is a column of ones. Since $6/5=2\cdot3\cdot5^{-1}$ and $5/4=2^{-2}\cdot5$, the coefficient rows relative to $(\log 2,\log 3,\log 5)$ are $(0,0,0),(1,1,-1),(-2,0,1)$. Subtracting the first from each other row gives $\rho=\delta=2$. Replacing the last ratio by $36/25$ instead doubles the second row, giving $\rho=1$ at the same $\delta$. One control with block gains $G=(0,1,2)^\top$ then suffices. For instance, take $U_j=(j-1)e_B$, where $e_B$ is the coordinate vector of species $B$.

For the original ratios the two extreme paths certify $f_*^4=5/4$, so $f_*\approx1.0573713$. The contact ratio is $\sqrt5/2$. Use $h_j=\sqrt{(\sqrt5/2)/\gamma_j}$ in Proposition~\ref{cycle}. A factor $1.05$ fails and $1.06$ suffices. Under the different convention $[1-\varepsilon,1+\varepsilon]$, solve $((1+\varepsilon)/(1-\varepsilon))^2=5/4$ to get $\varepsilon_*=9-4\sqrt5$. This is a sensitivity calculation. In a passive model one would check common thermodynamic conventions, omitted species and model structure before drawing physical conclusions. Cancellation alone establishes no dissipation.

\appendix
\section{Pair fields with a specified embedding}\label{pair}
Clear denominators, take squarefree parts and select monic irreducible factors $p_i$ of degree $n_i$ by rational factorization and real isolation \cite{lll,sag}. Rational endpoint roots can be handled directly. In the algebra
$\Q[X,Y]/(p_i(X),p_j(Y))$ of dimension $N=n_i n_j$, use the two companion matrices on the respective tensor factors to represent multiplication by $X,Y$. For $Z=X+tY$ compute the characteristic polynomial of its multiplication matrix $T$. Over $\mathbb C$ the algebra splits into one copy per ordered root pair, so the eigenvalues are the corresponding sums. Each pair of distinct pairs forbids at most one integer $t$ by collision. Try $1$ through $1+\binom N2$ until the polynomial is squarefree by gcd.

Factor the result over $\Q$ and select the factor $h$ containing $a_i+t a_j$ by refining both input intervals. The separation bound for the squarefree characteristic polynomial gives polynomial precision. For instance use disjoint open intervals around its real roots with margins a fixed fraction of a certified separation bound. Even if $p_i=p_j$, the intervals distinguish repeated selections of one root from distinct real conjugates.

Let $e$ represent the class of $1$. The columns $e,Te,\ldots,T^{N-1}e$ form a basis by the Vandermonde determinant. Express $X,Y$ in this basis. The algebra may have zero divisors. Only after reducing both expressions modulo $h$ do we work in the field $\Q[Z]/(h)$, identified with the selected pair field because it recovers both generators. Put $d=\deg h/n_i$. By the tower law $X^uY^v$ for $0\le u<n_i$, $0\le v<d$ form a basis there. Express $Y^d$ in it and subtract the expansion from $Y^d$. This monic polynomial over $K_i$ is minimal by degree, so its constant coefficient $c_0$ gives $d_{ij}=d$ and $n_{ij}=(-1)^d c_0\in K_i$.

All matrices have polynomial dimension. After clearing a common denominator, entries of a $k$th matrix power are bounded in absolute value by $N^{k-1}$ times the $k$th power of the maximum entry magnitude. Only polynomial $k$ occur. Minor bounds and fraction-free elimination give polynomial bit costs for characteristic polynomials, basis changes and reductions, also in the second basis calculation. The same reductions supply the multiplication table for the single-field algorithm.

\section{Regular roots and exact feasibility}\label{cost}
Write $T=(2+dD)^{O(d+1)}$ for a parameter bound whose absolute constant may increase. Assume $d>0$. Clear rational denominators in \eqref{bin}. Each product uses at most $D$ affine factors. Their coefficient one-norms multiply as upper bounds, giving polynomial-in-$L$ bit lengths times a parameter factor. There are at most $\binom{D+d}{d}$ monomials. The Jacobian determinant has degree at most $d(D-1)$ and can be interpolated on the grid from zero to that degree in each variable. Grid size, integer determinant costs and rational interpolation all fit $TL^{O(1)}$ by minor bounds.

First consider the \emph{regular system} $F(z)=0$, $\det J_F(z)\ne0$, without sign or flux constraints. The regular complex roots are isolated, even if other components have positive dimension. Affine B\'ezout for isolated points bounds their number by $D^d$ (equivalently perturb to generic equations, retaining every simple root). Adjoining an inverse to the determinant defines a finite rational variety, hence its coordinates are algebraic. All embeddings of the joint coordinate field give distinct regular roots. Thus its degree is at most $D^d$, also bounding $\Q(t)$.

\head{Projection and boxes}
Basu \cite[Thm.~2.27]{basu} for one existential block of at most $d$ variables and one free variable gives $(p\Delta)^{O(d+1)}$ ring operations and output size in polynomial count and degree, for $p$ predicates of degree at most $\Delta\ge2$. Intermediate and output integer bits are bounded by $\tau\Delta^{O(d+1)}$ for coefficient bit bound $\tau$. Here $p=O(d+1)$ and $\Delta\le 2+dD$. Decision queries can use a dummy free variable fixed to zero.

Project onto each coordinate separately. Evaluate identically zero polynomials by their signs. A finite projected set consists of roots of the remaining nonconstant output polynomials, since all signs are locally constant elsewhere. Isolate the squarefree product's real roots, evaluate signs there and keep disjoint rational open intervals for the selected values. Univariate gcd, isolation, sign determination and refinement have polynomial bit cost in dense size, for example by subresultants and separation bounds.

Grow boxes one coordinate at a time, testing the regular system with the current interval constraints. At most $D^d$ disjoint partial boxes survive per depth, since each requires a point. At most $dD^{2d}$ tests suffice. Reuse original interval endpoints throughout. At full depth each surviving box contains exactly one regular real point. Test each $t_i>0$ separately there by adding one inequality. After flux feasibility, export an individual ratio by projecting the boxed formula with $T' t_i=t_j$ onto $T'$. The box fixes the root and $t_i>0$, so the projection is a singleton. Use $i=1$ for the anchor ratios in Section~\ref{local} and arbitrary pairs for the rationality test in Appendix~\ref{rational}. No step puts $s$ sign constraints or the flux variables into nonlinear elimination. Polynomial operations on the resulting sizes and a fixed number of successive projection stages preserve the claimed bound.

\head{A rational LP with an algebraic right side}
Write the flux test $A_f q=b(z)$, $q\ge0$, where $A_f$ is rational and $b$ rational affine. By Farkas, the minimum of $p^\top b$ on $A_f^\top p\ge0$, $\|p\|_\infty\le1$ is zero on feasibility and negative otherwise. If there are no variables check $b=0$ directly. For dual dimension $p_0>0$ clear constraint rows to integers bounded including right sides by $B_0\ge1$. Let the affine entries have common denominator $U$ and numerators bounded by $T_0$. At every vertex,
\[
 p^\top b=(c_0+\textstyle\sum_i c_i z_i)/v,\qquad
 1\le v\le H,\quad |c_i|\le H,\quad H=p_0!B_0^{p_0}\max(U,p_0T_0,1)
\]
with integral coefficients by Cramer's rule. No vertices need be enumerated.

Let $C_0$ be the product of absolute leading coefficients of integral coordinate isolating polynomials, so $C_0 z_i$ are algebraic integers. Use a Cauchy bound $R\ge1$ for all conjugates of the coordinates. Every conjugate of the numerator multiplied by $C_0$ has modulus at most $U_0=C_0(d+1)HR$. Its nonzero norm has magnitude at least one. Thus every nonzero vertex value has magnitude at least
\[
 \epsilon=(HC_0 U_0^{D^d-1})^{-1}.
\]
The required precision fits $TL^{O(1)}$. Refine coordinate intervals until a rational approximation to $b$ has certified $\ell^1$ error below $\epsilon/4$, using the known affine coefficients. This changes the minimum by at most $\epsilon/4$. Solve the rational LP and reject precisely below $-\epsilon/2$. This handles boundary feasibility and completes the bit proof.

To output local rates one can forbid each flux in turn whenever feasibility survives. The resulting minimal support permits the independent solve in Theorem~\ref{deg}. Its entries are rational linear forms in the isolated tuple, divided by activities for the rates. This adds only polynomially many tests to the same bound.

\section{Rational rates and the cost of representing a state}\label{rational}
In a successful block group indices by $i\sim j$ when $t_j/t_i\in\Q$. Lemmas~\ref{elim} and \ref{ray} require every component of a rational realization to stay within a group. Conversely in each group choose a reference $i_G$ and solve the flux LP on that group alone with activities $t_i/t_{i_G}$. If feasible, rational solutions exist, giving rational rates. Restoring the common activity factor preserves balance. This is an exact test under \eqref{time}, since each ratio can be projected separately in its box and tested for minimal degree one.

For $2+2x-x^2-x^3=(2-x^2)(1+x)$ the unique positive equilibrium is $\sqrt2$. The activities $(1,\sqrt2,2,2\sqrt2)$ split the exponents into the groups $\{0,2\}$ and $\{1,3\}$. The prefix criterion of Section~\ref{local} gives positive symmetric fluxes between neighbours. Those edges cross groups and force $\sqrt2$ into the rate field by Lemma~\ref{ray}. Instead use the pairs $0\rightleftarrows2$ and $1\rightleftarrows3$, each with forward and reverse rates $1,1/2$. They reproduce the same vector field with rational rates. Inspecting only the first support would miss this possibility.

Private-tagged pairs $F_0\rightleftarrows F_0+X_1$ at rates $2,1$ and $F_i+X_i\rightleftarrows F_i+2X_{i+1}$ at equal rates impose $x_1=2$, $x_i=x_{i+1}^2$. Each volume is one and the rates are rational, but $x_m$ has degree $2^{m-1}$ by Eisenstein. Reversing the power relation by doubling the other complex instead gives the integer $2^{2^{m-1}}$. The compact rational-power representation in Section~\ref{local} avoids both expansions.

\section{Computational checks and proof scope}\label{replay}
For the first six primes with $m=6$, the following coefficients and prefix degrees reproduce Figure~1. Starting at $P_0(T)=T-1$, form $P_j(T)=\prod_{r}r^N P_{j-1}(T/r)$ over the two roots of $r^2-br-a_j=0$, where $N=\deg P_{j-1}$. The replay uses rational power sums. Squarefreeness checks distinctness. Theorem~\ref{sharp} proves that the terminal ratio has degree $2^m$.

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}\toprule
$p_j$&2&3&5&7&11&13\\\midrule
$a_j$&$257/512$&$131/256$&$41861/82944$&$10471/20736$&$8227/16384$&$289/576$\\
$\deg P_j$&2&4&8&16&32&64\\\bottomrule
\end{tabular}
\end{center}

Exact calculations in Python 3.11.15 with SymPy 1.14.0 reconstructed 40 ordered pairs across seven product tests, tested a 201-bit relation by valuations, and checked volume-two examples through rank 12, the failed prefix cut, alternative supports and both calibration examples. These are finite regression checks. Neither script implements the general field algorithm.

Whether fixed-rate recognition is polynomial in the input length alone remains open here. The equality test does not order unrestricted compressed products.

\section{Guide to the Lean statements}\label{formal}
The formalization uses Lean 4.35 and Mathlib. Its public declarations are in the namespace \texttt{ExactBalance}. Each line below identifies a mathematical step. The scope paragraphs in the main text distinguish these statements from the algorithmic estimates.

\head{Arithmetic (Theorem~\ref{rel})}
\texttt{relative\_norm\_criterion} treats individually algebraic positive real numbers. The ambient compositum serves to compare embeddings. The rows themselves use simple extensions of anchor fields. The declarations \texttt{norm\_annihilators} and \texttt{norm\_annihilators\_exist} express the weighted row tests by rational linear maps. The two basis statements are \texttt{integral\_relation\_basis} and \texttt{log\_coordinates}.

\head{Realizations (Lemmas~\ref{elim}, \ref{span} and~\ref{ray})}
\texttt{realized\_over\_iff} fixes the balance state and quantifies over all finite auxiliary networks. Loops may be retained because they cancel in both equations. The field constraint follows from \texttt{stationary\_ratio\_mem}. The declaration \texttt{maximal\_support} gives a simultaneous relaxed witness. The span and uniqueness statements are \texttt{flux\_span}, \texttt{connected\_span} and \texttt{equilibrium\_ratios}.

\head{Recognition (Theorem~\ref{decision} and Lemma~\ref{regular})}
The declaration \texttt{binomials\_iff\_monomials} gives the local equivalence used in \texttt{recognition\_iff}. The declaration \texttt{exists\_regular\_chart} constructs a real coordinate chart on the full normalized slice for any basis of affine relations. The two derivative statements \texttt{balanced\_regular} and \texttt{balanced\_jacobian} address the tangent kernel and the square derivative, respectively. Both block tests assume that no relaxed flux crosses blocks and that each block admits a connected relaxed witness and a locally balanced state. The matrix test \texttt{recognition\_matrix\_iff} uses \texttt{log\_compatibility\_iff}. For algebraic anchor ratios, \texttt{recognition\_norm\_iff} tests integer rows spanning the left kernel by relative norms, without a supplied logarithm basis. For Corollary~6, \texttt{cramer\_weight} bounds the sum of absolute coefficients before cancellation.

\head{Degree and rationality (Theorems~\ref{deg} and~\ref{sharp}, Appendix~\ref{rational})}
The strict sign used in the isolated-root argument follows from \texttt{jacobian\_negative}. For rational drifts and a feasible flux confined to blocks, suppose each block field contains all monomial ratios within that block. Then \texttt{rate\_degree\_bound} bounds the degree needed for rates at the same state by the product of the block degrees. For the tagged path, \texttt{sharp\_path\_degree} gives the minimum rate-field degree $2^m$. At the constructed state the terminal concentration ratio is the product of the successive ratios. Its minimal polynomial also has degree $2^m$. The statement \texttt{grouped\_iff} works for any real subfield containing the drift coefficients.

\head{Calibration (Theorem~\ref{adjust} and Proposition~\ref{cycle})}
The declaration \texttt{calibration\_iff} tests a fixed design. The declarations \texttt{calibration\_minimum} and \texttt{species\_calibration\_minimum} give the unrestricted and species-level minima, the latter assuming full row rank in each block. For a fixed tolerance, \texttt{cycle\_tolerance\_iff} gives the closed-walk criterion. The declaration \texttt{least\_cycle\_factor} proves attainment and the simple-cycle formula.

\head{AI assistance}
The author directed the research. Gemini Neon and GPT Astra 6.3 were the main AI tools. AI assistance included mathematical arguments, exact checks, \href{https://github.com/lixiviant-ai/palomar-disguised-complex-balance/tree/3b5d94144387aabddd2670ef030e79056f6540f5}{Lean formalization} and editing. GPT-6 in Codex also contributed to formalization and editing.

\begingroup\small\raggedright
\bibliographystyle{unsrt}
\bibliography{references}
\endgroup
\end{document}